\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={A six-vertex Mahler inequality in the plane},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Mahler inequality, inscribed polygons, stability, polar area},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\area}[1]{\lvert #1\rvert}
\newcommand{\pp}{\mathcal P}
\newcommand{\qq}{\mathcal Q}
\newcommand{\ex}{\mathcal E}
\newcommand{\para}{\mathcal R}
\newcommand{\ttt}[1]{{\small\texttt{#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cut}{\operatorname{cut}}

\newcommand{\eps}{\varepsilon}

\newcommand{\intro}[1]{\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\ttl}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\phead}[2]{\subsection{#2}\label{sect:#1}}
\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Convex geometry}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent A six-vertex Mahler inequality in the plane\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
Let $H_n(B)$ be the largest area of a polygon with at most $n$
vertices in a centrally symmetric planar convex body $B$ centered at the
origin. We prove the inequality $H_6(B)|B^\circ|\ge8$ conjectured by
L\'angi and Wang. In fact, $B$ contains a triangle of area at least
$4/|B^\circ|$. Besides parallelograms, the six-vertex equality cases form
a one-parameter family of octagons up to linear equivalence. With seven
or more vertices only parallelograms remain. The excess over $8$ is
comparable to the relative inclusion distance to the corresponding
equality family, uniformly in the vertex budget. The proof converts
polar area into a weighted partition problem on a cyclic list. A finite
integer certificate, checked in Lean along with the unrestricted
inequality, yields a partition into three consecutive blocks. The same
argument gives a construction by equal polar sectors in linear
arithmetic time for polygons in cyclic order.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Mahler inequality, inscribed polygons, stability, polar area.\par
\smallskip\noindent\href{https://github.com/DamienHarry/six-vertex-mahler/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace six-vertex-mahler \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\section{The inequality and its extremizers}
The planar symmetric Mahler inequality gives a lower bound for the
product of the areas of a body and its polar. How much of the body can
one discard while retaining this bound? Six well-chosen points suffice.
The freedom to discard the rest changes the equality cases, and a
seventh point already restores the equality cases of the original
inequality.

Area is ordinary two-dimensional Lebesgue measure. Throughout,
\(B\subseteq\RR^2\) is compact and convex with nonempty interior and \(B=-B\).
Put
\[
 B^\circ=\{y:\langle x,y\rangle\le1\ \text{for all }x\in B\},
 \qquad H_n(B)=\max_{S\subseteq B,\ \#S\le n}\area{\conv S}.
\]
Let \(D(B)\) be twice the largest area of a triangle in \(B\). These maxima
exist. For example, represent a hull by a list of \(n\) points, allowing
repetitions. If a sequence of lists converges, their hulls are eventually
in every open neighborhood of the limiting hull. Indeed, one may use the
convex \(\eps\)-neighborhood of this hull. Outer regularity gives upper
semicontinuity of area. The domain of lists is compact.

\begin{thm}\label{main}
For every such \(B\) and every \(n\ge6\),
\begin{equation}\label{chain}
 8\ \le\ D(B)\area{B^\circ}\ \le\ H_6(B)\area{B^\circ}\
 \le\ H_n(B)\area{B^\circ}\ \le\ \area B\area{B^\circ}.
\end{equation}
Some centrally symmetric hull of at most six points in \(B\) has
area \(D(B)\). All four products are \(8\) for every centered parallelogram.
\end{thm}

The six-vertex assertion resolves Conjecture~1 of L\'angi and Wang \cite[\S7, p.~16]{LW}. In the normalization
of that paper the maximum Holmes--Thompson area is
\(H_n(B)\area{B^\circ}/\pi\). Its minimum is \(8/\pi\) for \(n\ge6\)
and \(4/\pi\) for \(n=3\), since \(D=2H_3\). The final product in \eqref{chain} gives the classical
planar symmetric Mahler inequality. Another interpretation uses a theorem
of Bambah and Rogers \cite{BR}, as stated in \cite[p.~3]{Kallus}.
The largest fundamental area of a lattice whose translates of \(B\) cover
the plane equals \(D(B)\). Thus \(\area B\area{B^\circ}\ge8\vartheta_L(B)\),
where \(\vartheta_L(B)\) is the least lattice covering density.

\intro{The equality family}
For vectors \(x,y\) write \([x,y]=x_1y_2-x_2y_1\).
Let \(\para\) be the family of nondegenerate parallelograms centered at the
origin. Enlarge it to \(\ex\) by adjoining centrally symmetric convex
octagons centered at the origin whose eight genuine counterclockwise edge
vectors \(e_i\) satisfy
\begin{equation}\label{ear}
 [e_0,e_1]=[e_1,e_2]=\cdots=[e_7,e_0].
\end{equation}
This means that every ear cut off by deleting one vertex has the same area.
For a family invariant under linear changes of coordinates \(\mathcal C\) use the distance
\[
 d_{\mathcal C}(B)=
 \inf\{d\ge0:P\subseteq B\subseteq(1+d)P\text{ for some }P\in\mathcal C\}.
\]
This is the multiplicative inclusion factor minus one, with changes of
coordinates absorbed in the comparison family. We write \(X\lesssim Y\)
if \(X\le C Y\) for an absolute constant \(C\), and \(X\asymp Y\) if both
comparisons hold.
\begin{thm}\label{stab}
Put \(\delta=D(B)\area{B^\circ}-8\) and
\(\Delta_n=H_n(B)\area{B^\circ}-8\). Uniformly over all bodies above,
\[
  \delta\asymp\Delta_6\asymp d_{\ex}(B),
  \qquad
  \Delta_n\asymp d_{\para}(B)\quad(n\ge7).
\]
The zero sets are exactly \(\ex\) in the first comparison and \(\para\)
in the second. All constants are independent of \(n\).
\end{thm}
\begin{figure}[ht]
\centering
\includegraphics[width=.95\linewidth]{models.pdf}
\caption{Three equality bodies for six vertices. The green hull omits two
opposite ears of the octagon. The dashed segments mark an alternating
triangle. In the middle model the two gaps between successive radii alternate.}
\label{fig:model}
\end{figure}

\intro{A rational model}
Take the convex hull of \((1,0),(4/5,3/5),(0,1),(-3/5,4/5)\) and
their negatives. Each ear has area \(1/5\), the body has area \(14/5\)
and the polar has area \(10/3\). Deleting two opposite vertices
leaves area \(12/5\). Deleting one leaves \(13/5\). Thus the optimal
products for six and seven vertices are \(8\) and \(26/3\),
respectively. Section~\ref{sec:global} proves optimality of the
six-point choice, and \eqref{model} places the example in the full family.

The stability of the planar volume product for the whole body has been studied
by B\"or\"oczky, Makai, Meyer and Reisner \cite{BMMR}. Here the permitted
vertex count changes the equality family. The proof below gives uniform
estimates even when alternate octagon edges shrink to zero.

\intro{Methodology}
The finite step compares integers. Appendix~\ref{app} gives the two tables
and a reconstruction. The Lean development verifies the
certificate, the main lower bound for arbitrary bodies and attainment.
The classification, stability estimates and equal-sector algorithm
are proved in the text.

An ordered pair of edges is weighted by its absolute determinant.
The polar gives times at which the weight rows balance. The weighted
separation produced by three cuts measures a realizable area, while the
quadratic expression that we must beat is fixed by the polar area.
A common random rounding preserves the times in expectation. We use two
additional independent copies of this rounding and compare four labels
at once. Appendix~\ref{small} gives a smaller alternative certificate. The passage from the certificate back to geometry works for every polygon size. Strict terms in the same comparison localize the
polar near an extremal polygon. A second, local argument gives linear
stability. Appendix~\ref{app:sectors} follows the cuts back to
supporting points. It gives the equal-sector construction, an example
where the constraint changes the optimum and a stability estimate for
the constrained maximum.

\section{From a polygon to a cyclic list}\label{sec:geometry}
For three vectors put \(F(x,y,z)=[x,y]+[x,z]+[y,z]\). It equals
\([z-x,-y-x]\), twice the signed area of the triangle with vertices
\(x,z,-y\). On a symmetric disk, the maximum of \(F\) over three points
is therefore \(D(B)\).

The maximum area of a hull of at most three antipodal pairs is also \(D(B)\).
Indeed, for any \(x,y,z\) take representatives of the three pairs in
a half-open semicircle and arrange them by polar angle. The triangles
from the origin to consecutive representatives and their negatives have
disjoint interiors and total area
\(\abs{[x,y]}+\abs{[x,z]}+\abs{[y,z]}\ge F(x,y,z)\).
Repeated rays contribute zero-width sectors and zero vectors can be
handled by continuity. Conversely, the alternating vertices of a
centrally symmetric hexagon give a triangle of half its area by the
shoelace formula. The same holds for three vertices of a parallelogram.
This proves \(D\le H_6\) and explains the witness in Theorem~\ref{main}.
In fact \(D=H_6\) by the known existence of a centrally symmetric maximizer
\cite[Lemma~4.2]{LW}. Our proof of the bound needs only \(D\le H_6\).

\subsection{Polar time and row balance}
Suppose first that \(B\) is a polygon. List its genuine vertices in positive
order as \(v_i\), with \(v_{i+n}=-v_i\). In Sections~\ref{sec:geometry}--\ref{sec:sum},
\(n\) denotes the number of vertices in a half-turn. Define
\[
 e_i=v_{i+1}-v_i,\quad k_i=[v_i,v_{i+1}],\quad
 z_i=e_i/k_i,\quad C_{ij}=\abs{[e_i,e_j]},\quad A=\area{B^\circ}.
\]
The origin is interior, so \(k_i>0\). Strict turning of the genuine edges
gives \([e_i,e_j]>0\) for \(i<j<i+n\). The clockwise quarter-turn
\(R(a,b)=(b,-a)\) sends \(z_i\) to a vertex of \(B^\circ\) because
\(\langle x,Rz_i\rangle=[x,e_i]/k_i\le1\) on \(B\) with equality at both
ends of the edge. Conversely a polar vertex has two independent active
constraints, which specify a supporting edge of \(B\). The \(Rz_i\) occur
in positive order. In particular,
\[
 a_i=[z_i,z_{i+1}]>0,\quad
 \sum_{i=0}^{n-1}a_i=A,\quad w_i=a_i/A,\quad
 s_0=0,\quad s_{i+1}=s_i+w_i .
\]
Extend the lists by \(s_{i+n}=s_i+1\), \(z_{i+n}=-z_i\). Since
\([v_{i+1},z_i]=[v_{i+1},z_{i+1}]=1\), the difference of the two normals
before rotation is parallel to \(v_{i+1}\). Its determinant with \(z_i\)
gives
\begin{equation}\label{step}
 z_{i+1}-z_i=-a_i v_{i+1},
 \qquad \sum_{j=i}^{i+n-1} w_j v_{j+1}=2z_i/A .
\end{equation}

Set \(t_i=24s_i\) for \(0\le i<n\). For a list \(t\) on this half-turn
use the lifted differences
\[
 d_{ij}(t)=t_j-t_i+24\ind_{\{j<i\}},
 \qquad r_{ij}(t)=12-d_{ij}(t).
\]
This convention retains both 0 and 24 after rounding. In all sums over
the half-turn the indices independently run from 0 to \(n-1\).

\begin{lem}\label{balance}
The time list satisfies
\begin{equation}\label{identities}
 \sum_j C_{ij}r_{ij}(t)=0,\qquad
 E:=\sum_{i,j}C_{ij}\big(144-r_{ij}(t)^2\big)=2304/A .
\end{equation}
\end{lem}
\begin{proof}
Fix \(i\), and lift \(j\) to the interval \(i<j\le i+n\) so that
\(C_{ij}=[e_i,e_j]\). The endpoint has zero weight. Telescoping yields
\[
 \sum_{j=i+1}^{i+n} C_{ij}=[e_i,-v_i-v_{i+1}]=2k_i .
\]
Summation by parts and \eqref{step} give
\[
 \sum_{j=i+1}^{i+n} C_{ij}(s_j-s_i)
 =\left[e_i,-v_{i+1}-\sum_{j=i}^{i+n-1}w_jv_{j+1}\right]
 =[e_i,-v_{i+1}-2z_i/A]=k_i.
\]
This proves the balance. For \(i<j<n\) put \(q_{ij}=s_j-s_i\).
Multiply each balance equation by \(s_i\), sum, and pair the two
orientations to get \(\sum_{i<j} C_{ij} q_{ij}(1-2q_{ij})=0\).
Consequently
\begin{align*}
 \sum_{i<j} C_{ij} q_{ij}(1-q_{ij})
 &=\tfrac12\sum_{i<j} C_{ij} q_{ij}
 =\tfrac12\sum_{m=0}^{n-1} w_m \sum_{i\le m<j} C_{ij} \\
 &=\sum_{m=0}^{n-1} w_m[v_0,v_{m+1}]
 =[v_0,2z_0/A]=2/A .
\end{align*}
For the penultimate line the inner cut weight is
\([v_{m+1}-v_0,-v_0-v_{m+1}]=2[v_0,v_{m+1}]\).
Each unordered pair contributes twice \(24^2 C_{ij}q_{ij}(1-q_{ij})\)
to \(E\).
\end{proof}

\subsection{Cuts give actual polygons}
For a nondecreasing integer list \(0\le b_i\le24\), and \(0\le m<8\),
color the positions on the 24-circle in three consecutive blocks.
The boundaries are just after \(m,m+8,m+16\). More precisely,
\[
 c_m(x)=\left\lfloor\frac{(x-m-1)\bmod24}{8}\right\rfloor,\quad
 S_m(x,y)=\ind_{\{c_m(x)\ne c_m(y)\}},\quad
 \cut(b,m)=\sum_{i,j} C_{ij} S_m(b_i,b_j).
\]
Only equality of colors matters. Always
\begin{equation}\label{cutupper}
             \cut(b,m)\le2D(B).
\end{equation}
To see this, start a lifted half-turn at one block boundary, negating
the wrapped vectors so they remain in order. Delete empty blocks.
If \(V_1,\ldots,V_h\) are their starting vertices and
\(V_{h+1}=-V_1\), the block sums are \(f_a=V_{a+1}-V_a\). We have
\[
 \frac12\cut(b,m)
 =\sum_{a<b}[f_a,f_b]
 =\sum_a[V_a,V_{a+1}].
\]
The first equality expands positive determinants between distinct blocks.
The second uses \([V_1,\sum f_a]=0\).
This last sum is the area of the hull of the \(h\le3\) pairs
\(\pm V_a\). It vanishes for just one block. Taking all edges as individual
blocks also gives \(\sum_{i<j}C_{ij}=\area B=\sum_i k_i\).

\begin{figure}[ht]
 \centering
 \includegraphics[width=.91\linewidth]{grouping.pdf}
 \caption{Three cyclic blocks of edges and their sums. Opposite blocks use
 the same color. The triangle with vertices \(A,C,-B\) has half the area of
 the resulting symmetric hexagon.}
 \label{fig:cuts}
\end{figure}

In view of \eqref{identities} and \eqref{cutupper}, it suffices to find a
rounded list and a phase with \(144\cut(b,m)\ge E\).
Uniformly shifting three equally spaced cuts on the continuous circle
would separate two points a fraction \(q\le1/2\) of a turn apart with
probability \(\min(3q,1)\). This falls below \(4q(1-q)\) for \(0<q<1/4\).
The next construction lets a second pair influence the phase. The key
freedom is to add a correction whose total is zero by row balance.

\section{The integer certificate}\label{sec:cert}
\subsection{Three roundings and two tables}
Draw a uniform \(U\in[0,1)\) and use the same offset on every label,
\[
 b_i=\lfloor t_i+U\rfloor .
\]
Each \(b_i\) has mean \(t_i\), so \(r_{ij}(b)\) has mean \(r_{ij}(t)\).
Only the finitely many intervals cut out by the breakpoints
\(1-\{t_i\}\) matter. Let \(a,b,c\) denote three independent copies of this
random list.

The appendix gives nonnegative integers \(p_{d,m}\) for
\(0\le d\le12,\ 0\le m<8\), and signed integers \(g_{xy}=g_{yx}\) for
\(0\le x,y\le24\). For a pair of positions \(x,y\) on the 24-circle, take
\(\ell=(y-x)\bmod24\). If \(\ell\le12\), assign the eight masses
\begin{equation}\label{mass}
 M_m(x,y)=p_{\ell,(m-x)\bmod8}+p_{\ell,(y-m-1)\bmod8}.
\end{equation}
For \(\ell>12\) exchange the positions. The table gives the same answer in
either order at \(\ell=12\). Write
\[
 h(z,w)=\sum_{m=0}^7M_m(z,w),\qquad
 J(x,y,z,w)=\sum_{m=0}^7 M_m(z,w)(1-S_m(x,y)).
\]
The masses are symmetric in their two arguments and \(h\) is strictly
positive. Translation of all positions by an integer \(s\) shifts the
mass and the color test by the same phase \(s\bmod 8\). In particular
\(h,J\) are translation invariant. These assertions follow from the
definitions and the eight half-turn entries, or by a direct finite check.

For any nondecreasing integer list \(c\) with entries in \([0,24]\), use two lifts
\[
 d^-_{ik}=c_k-c_i+24\ind_{\{k<i\}},\qquad
 d^+_{ik}=c_k-c_i+24\ind_{\{k\le i\}},
 \qquad
 G_c(i;k,l)=g_{d^-_{ik},d^-_{il}}+g_{d^+_{ik},d^+_{il}}.
\]
Thus \(G_c\) uses twice the usual entry unless the target label coincides
with an anchor label. The two lifts then average the two orders of a tie
with the same overall factor of two. The original label order fixes the lift, even at equal
rounded values.

For a target pair \(i,j\) and an anchor pair \(k,l\) put
\begin{align}
 L_{abc}(ij\mid kl)
 &=r_{ij}(a)r_{ij}(b)h(c_k,c_l)-144J(c_i,c_j,c_k,c_l) \notag\\
 &\quad+6\big(r_{ij}(a)+r_{ij}(b)\big)
       \big(G_c(i;k,l)-G_c(j;k,l)\big),\label{atomic}\\
 T(ij\mid kl)
 &=L_{abc}(ij\mid kl)+L_{bca}(ij\mid kl)+L_{cab}(ij\mid kl).
 \label{cyclic}
\end{align}
All quantities in \eqref{atomic} are integers. The cyclic sum \(T\) is
symmetric in the three roundings because \(L\) is symmetric in its first
two. Exchanging the anchors preserves \(T\), and exchanging distinct
targets negates both their residuals and their difference of \(G\)'s.
Thus we may orient either pair as convenient.

\subsection{Four slots}
On four ordered slots \(0,1,2,3\), subtract the first position from each
rounded list, obtaining rows of the form \(A=(0,x,y,z)\). Compute
\eqref{atomic}--\eqref{cyclic} on these slots, treating them as distinct
labels even when their values agree. For rows \(A,B,C\) write
\begin{align}
 U(ij\mid kl)&=T(ij\mid kl)+T(kl\mid ij),\notag\\
 \pp(A,B,C)&=U(01\mid23)+U(02\mid13),\notag\\
 \qq(A,B,C)&=U(03\mid12)+U(02\mid13). \label{scores}
\end{align}
Here \(T\) uses the three rows \(A,B,C\). A row is admissible when
\(0\le x\le y\le z\le24\) with all entries integral.

\begin{lem}[Finite check]\label{finite}
For admissible rows \(A\le B\le C\le A+\mathbf 1\) in coordinatewise
order, both scores in \eqref{scores} are nonnegative.

In addition, let \(A=(0,x,y,z)\) be admissible, with \(x\le1,\ z-y\le1\),
and at least one coordinate outside \(6\ZZ\). If
\(G=(0,0,6j,6j)\) with \(0\le j\le4\) differs from \(A\) by at most one
in each coordinate, then
\begin{equation}\label{strict}
 \qq(A,A,A)\ge m_0,\qquad \qq(A,A,G)\ge m_0,\qquad
 m_0=43\,423\,691\,233\,886\,208 .
\end{equation}
The first bound in \eqref{strict} holds whether or not such a \(G\) exists.
\end{lem}

\begin{proof}[Proof by exact enumeration]
Run through the \(\binom{27}{3}=2925\) weakly increasing triples
\(0\le x\le y\le z\le24\) for \(A\).
In each coordinate \(q\) of this triple the corresponding entries of
\(B,C\) can only be
\[
             (q,q),\qquad(q,q+1),\qquad(q+1,q+1).
\]
Keep the initial zero and discard inadmissible rows. Evaluate the two sums
in \eqref{scores} by integer addition, subtraction and multiplication
using \eqref{mass}--\eqref{cyclic}. For \eqref{strict}, restrict \(A\)
as stated, and loop over the five possible \(G\)'s. The results are
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Test & Values & Zeros & Smallest positive value\\
\midrule
Both scores on \(67\,525\) triples & \(135\,050\) & 360 &
\(272\,892\,149\,784\,576\)\\
Pure off-grid score & 91 & 0 & \(142\,088\,921\,548\,987\,392\)\\
Mixed off-grid score & 35 & 0 & \(43\,423\,691\,233\,886\,208\)\\
\bottomrule
\end{tabular}
\end{center}
There are no negative values. The ancillary program \ttt{grid.py}
implements this enumeration. The proofs of
\ttt{Hex.Table.finite\_claim} and \ttt{Hex.Table.strict\_cluster}
perform the finite checks in the Lean kernel. Both tables are included
below so that the calculation can be reproduced without the search
procedure.
\end{proof}

\intro{Why these rows suffice}
Fix any four weakly ordered labels \(i\le j\le k\le l\). A rounded
difference from the first label is
\[
 \lfloor t_j+U\rfloor-\lfloor t_i+U\rfloor
 =\lfloor t_j-t_i+\{t_i+U\}\rfloor ,
\]
where braces denote fractional part. Each of the three coordinates is
nondecreasing in this new common offset and rises at most once, by one.
Thus at most four rows occur. Three draws can be sorted into the order of
Lemma~\ref{finite}, and sorting leaves both scores unchanged.
Translation leaves all the expressions unchanged as well.

\intro{Origin of the certificate}
For a fixed grid the requirements on \(p,g\) are linear, although the
eventual comparison is cubic in the rounding probabilities. We searched
for nonnegative phase masses and a symmetric correction with the extra
reflection symmetry \(g_{xy}=-g_{24-x,24-y}\). The grid size 24
accommodates both third-turn cuts and quarter-turn extremizers. We imposed
the inequalities on cells where the relative floors and their order of
change are fixed. Averaging three independent states on each such cell
gives exactly the cubic coefficients checked by our second implementation.
A floating-point linear program suggested a feasible face. Exact rational
elimination on 277 nearly tight rows of rank 70, followed by clearing
denominators, gave the two tables. Only the resulting integer inequalities
enter the proof.

\section{Summing the certificate}\label{sec:sum}

\begin{lem}\label{four}
For every realized triple of roundings,
\[
             \sum_{i,j,k,l} C_{ij} C_{kl}\, T(ij\mid kl)\ge0 .
\]
\end{lem}
\begin{proof}
Sort the four indices, with possible repetitions, into \(i\le j\le k\le l\).
Their three pairings are related by
\begin{equation}\label{plucker}
 C_{ik}C_{jl}=C_{ij}C_{kl}+C_{il}C_{jk}.
\end{equation}
This follows by expanding \(2\times2\) determinants, using the edge order
to remove absolute values. Put \(m_r\) equal to the multiplicity of the
label \(r\) in this multiset. Its contribution to the ordered sum is
\begin{equation}\label{sorted}
 \frac4{\prod_r m_r!}
 \big(C_{ij}C_{kl}\pp+C_{il}C_{jk}\qq\big) .
\end{equation}
For distinct labels, first pair them into two unordered pairs and choose
which is the target. Each such choice has four orientations. Substitution
of \eqref{plucker} yields \eqref{sorted}.

Here are the details for coincidences. Summing over the 24 permutations
of distinguished slots counts each ordering \(\prod_r m_r!\) times.
With the actual two-lift correction \(G_c\), this gives the preceding
pairing formula before replacing true labels by distinct slots. For
\(\pp\) we need only the case \(i<j\le k<l\), and the sole possible tie
is \(j=k\). For \(\qq\) it suffices to have \(i\le j<k\le l\), so
\(i=j\) and \(k=l\) are the possible ties. In either score, exchanging the
slots of any such tied pair permutes the four directed pairings in that
score. Within each target or anchor pair the true labels are distinct.
For a fixed target point at most one anchor can tie it. Averaging over
orders within each tie replaces the doubled single-lift value by exactly
the two-lift sum, since the tied distance is 0 in one order and 24 in
the other. The other factors are unchanged. Thus each relevant sum is
equal to its distinct-slot value. If a prefactor vanishes its score
does not matter. This proves \eqref{sorted} in every case, and its sign
follows from Lemma~\ref{finite}.
\end{proof}

Let \(\mathcal T\) be the expectation of the ordered sum in
Lemma~\ref{four}. Average \eqref{atomic} first over \(a,b\), keeping \(c\)
fixed. The residual product has mean \(r_{ij}(t)^2\). For fixed anchors,
the sum of the correction terms over ordered targets is
\[
 24\sum_i G_c(i;k,l)\sum_j C_{ij}r_{ij}(t)=0 .
\]
Indeed the second half becomes the first by exchanging \(i,j\),
since \(C_{ii}=0\) and the residual is antisymmetric off the diagonal.
The collision term combines with the squared residual to give
\begin{equation}\label{expectation}
 0\le\mathcal T
 =3\,\EE_c\sum_{k,l} C_{kl}\sum_{m=0}^7
 M_m(c_k,c_l)\big(144\cut(c,m)-E\big).
\end{equation}
The factor three uses identical distributions of the cyclic terms.
The mass is positive in total and the polygon spans the plane.
Consequently some cut satisfies \(144\cut(c,m)\ge E\). By
\eqref{cutupper} and \eqref{identities},
\(288D(B)\ge2304/A\), as claimed.

\intro{Passage to all disks}
Choose an increasing sequence of symmetric inscribed polygons \(B_j\)
whose union is dense in \(B\), starting with two independent pairs.
The polars decrease to \(B^\circ\) and the first polar is bounded.
Continuity of measure from above and \(D(B_j)\le D(B)\) yield
\(D(B)\area{B^\circ}\ge8\). All products in \eqref{chain} are invariant
under invertible linear changes of coordinates because polarity acts by
the inverse transpose. The square \([-1,1]^2\) has area 4, its polar
has area 2, and three corners give a triangle of area 2. This proves
Theorem~\ref{main}.

\section{Which bodies attain the bound?}\label{sec:global}
We first identify a family of equality bodies and prove a global
square-root estimate. This already gives the full equality classification.
Section~\ref{sec:linear} improves the rate to linear.

\subsection{The octagons}
For a genuine centrally symmetric octagon, the four times are equally
spaced on the 24-circle if and only if \eqref{ear} holds. Indeed, with
equally spaced times the two neighbors in each balance equation have
residuals \(6,-6\) and the opposite slot has residual zero. Conversely
\eqref{ear} makes this time assignment a solution. Two solutions in the
same order differ by a constant. Subtraction eliminates the wrap terms,
leaving \(\sum_j C_{ij}(b_i-b_j)=0\) for their difference \(b\).
Evaluate at a largest \(b_i\) and use positivity off the diagonal.

Write \(w\) for the common determinant. The energy identity now gives
\[
 8/A=3w+C_{02}+C_{13}=\area B-w .
\]
Omit a pair of opposite vertices. The two removed ears have area \(w/2\)
each, so the remaining symmetric hexagon has area \(8/A\).

To see that no six-point hull has greater area, fix all points except one
and write \(Q\) for their hull. The area of \(\conv(Q\cup\{x\})\) is convex
in \(x\). For two-dimensional \(Q\), the added area is the sum over
counterclockwise edges \(ab\) of
\(\max(0,-[b-a,x-a])/2\), by the fan of visible edges. For a segment
use the absolute triangle determinant, and for a point the area is zero.
Thus each point can be moved to a vertex of \(B\) without decreasing
area. Complete to six distinct vertices if necessary. Omitting two
nonadjacent vertices loses area \(w\). For adjacent omissions the lost
area is \(w+[e_i,e_{i+2}]/2>w\) for the three consecutive edges spanning
the omitted vertices. This proves equality for every member of \(\ex\).

\subsection{A strict comparison on two intervals}
Normalize the polygon so that \(K=B^\circ\) has area 1 and
\(r\mathbb D\subseteq K\subseteq R_0\mathbb D\) for absolute positive radii,
where \(\mathbb D\) is the Euclidean unit disk. Indeed, use a pair in
\(K\) with maximum absolute determinant as basis. The transformed body
contains the coordinate diamond and lies in the unit square. Rescale to
area 1. We allow a fixed relaxation of the radii for limits.

Write \(x_i=Rz_i\) in the notation of Section~\ref{sec:geometry}.
Interpolate \(x(t_i)=x_i\) linearly on each time interval and extend by
\(x(t+24)=-x(t)\). By \eqref{step}, on the edge starting at \(t_i\),
\[
 [x,x']=1/24,\qquad x'=-Rv_{i+1}/24,\qquad
 x'(t_i+)-x'(t_i-)=-k_i x_i/24.
\]
Thus \(x\) is uniformly Lipschitz. Put
\(\nu=\sum_i k_i\delta_{t_i}\) on the 24-circle, with point masses written
as \(\delta_t\), and write \(W=\nu([0,24))=\area B\asymp1\).
For \(\rho_q(s)=\dist(s,q\ZZ)\) we have
\begin{equation}\label{ang}
 \abs{[x(s),x(t)]}\asymp\rho_{24}(s-t),
 \qquad C_{ij}=k_i k_j\abs{[x_i,x_j]} .
\end{equation}
Indeed the polar angle increases at speed \(1/(24\abs x^2)\) almost
everywhere, through \(\pi\) in a half-turn. The two complementary
angular differences are therefore comparable to the two corresponding
time differences. Use \(\sin u\asymp\min(u,\pi-u)\) on \([0,\pi]\).

For this normalization \(\delta=D(B)-8\). By \eqref{expectation} and
\eqref{cutupper},
\begin{equation}\label{upperT}
 0\le\mathcal T\le 3\cdot 288\cdot 2W\max_{z,w}h(z,w)\,\delta .
\end{equation}
Let \(I,J\) be disjoint intervals of \([0,24)\), each of length at most
one, at circle distance at least some fixed \(\sigma>0\).
Consider a sorted quadruple with two times in each interval, allowing
repetitions. In a normalized rounded row \(A=(0,x,y,z)\) the two
within-interval gaps are \(x,z-y\le1\).
Call a row aligned if all entries are multiples of six. At most one
aligned row can occur, and it is necessarily \((0,0,6j,6j)\).

Let \(q\) be the probability of an unaligned row. If \(q>0\), some such
row \(A\) has mass \(p\ge q/4\), since at most four rows occur.
In the expected second score retain only the events \((A,A,A)\) and
\((A,A,G)\), where \(G\) is the aligned row if it occurs. From
\eqref{strict} we obtain
\[
              \EE\qq\ge m_0p^2(p+1-q)\ge m_0q^2/64.
\]
This bound also holds if \(q=0\). For any two of the four times \(s,t\)
their rounded difference assumes at most two consecutive integer
values with mean \(s-t\). If the aligned event has positive probability
then one value is a multiple of six with probability at least \(1-q\).
Otherwise use \(\rho_6\le3\). In either case
\(\rho_6(s-t)\le3q\) and hence \(\EE\qq\gtrsim\rho_6(s-t)^2\).

In \eqref{sorted} the coefficient \(C_{il}C_{jk}\) is bounded below by
a positive constant times \(k_i k_j k_k k_l\) by \eqref{ang}, with a
constant depending on \(\sigma\). The multiplicity factor
\(4/\prod m_r!\) counts precisely the orderings within the two
intervals. For each such ordering the bound on \(\EE\qq\) applies to
the first selected time in each interval. Summing and using
\eqref{upperT} gives
\[
 \nu(I)\nu(J)\int_{I\times J}\rho_6(s-t)^2\,d\nu(s)\,d\nu(t)
 \ \lesssim_\sigma\ \delta .
\]
Cauchy--Schwarz thus yields, even for intervals of zero mass,
\begin{equation}\label{IJ}
 \int_{I\times J}\rho_6(s-t)\,d\nu(s)\,d\nu(t)
 \ \lesssim_\sigma\ \sqrt{\delta}.
\end{equation}

\subsection{One phase for the whole body}
Since \(\iint\abs{[x(s),x(t)]}\,d\nu(s)\,d\nu(t)=2W\), we can choose an
absolute \(0<\rho<1\) so that pairs at circle distance at most \(\rho\)
contribute at most \(W\). This uses \eqref{ang} and the uniform upper
bound for \(W\). Partition \([0,24)\) into a fixed number of equal
half-open bins of width at most \(\rho/8\).
The integral over pairs at distance greater than \(\rho\) is at least \(W\).
Since the integrand is bounded and \(W\asymp1\), some pair of bins \(I,J\)
meeting this set of pairs has product mass bounded below. Their separation is at least \(3\rho/4\).

Any bin \(L\) is separated by \(\rho/4\) or more from at least one of
\(I,J\). If only from \(J\), use
\(\rho_6(s-t)\le\rho_6(s-u)+\rho_6(u-t)\) and average \(u\) over
\(J\) with its conditional probability. Applying \eqref{IJ} to
\((L,J)\) and \((J,I)\) gives it also for \((L,I)\) with a uniform
constant. Sum over \(L\) and average over \(I\). There is a phase
\(\alpha\) with
\begin{equation}\label{single}
 \int\rho_6(t-\alpha)\,d\nu(t)\lesssim\sqrt{\delta}.
\end{equation}

\subsection{Projection to an equality polygon}
Write \(s_i'=\alpha+6i\) and \(Z_i=x(s_i')\). Interpolate the \(Z_i\)
linearly by \(p\) in time. On each interval the difference \(x-p\) is
the sum of the piecewise linear tents formed by the interior derivative
jumps. A unit derivative jump at \(t\) gives a tent of height at most the
distance from \(t\) to the nearer endpoint. This follows by subtracting
the chord from the function \(s\mapsto(s-t)_+\).
Consequently \eqref{single} and the jump formula give
\(\|x-p\|_\infty\lesssim\sqrt\delta\).
On a single interval the difference of the integrals of \([x,x']\) and
\([p,p']\) is the integral of \([x-p,x'+p']\), by integration by parts
with equal endpoint values. Both curves have bounded speeds. Thus
\begin{equation}\label{knots}
                 [Z_i,Z_{i+1}]=1/4+O(\sqrt\delta).
\end{equation}

For small \(\delta\), use \(Z_0,Z_1\) as basis of determinant \(D_*>0\)
bounded away from zero. Write
\(Z_2=-aZ_0+bZ_1,\ Z_3=-cZ_0+dZ_1\). The successive determinants
in units of \(D_*\) are \(1,a,bc-ad,d\). Hence \(a,d=1+O(\sqrt\delta)\)
and \(bc=2+O(\sqrt\delta)\). Both \(b,c\) are positive by angular order.
Convexity at \(Z_1,Z_2\) gives
\(b\le1+a,\ c\le a+bc-ad\), respectively. Thus both \(b,c\) belong to
\([1-O(\sqrt\delta),2+O(\sqrt\delta)]\).
Replace \(a,d\) by 1, \(b\) by its nearest point in \([1,2]\), and \(c\)
by 2 divided by the new \(b\). The four knots move by \(O(\sqrt\delta)\).

The new knots and their negatives span a polygon \(\widehat K\) of area
\(4D_*\) with equal successive vertex determinants. The angular order
follows from the coordinates, and the turns in units of \(D_*\) are
alternately \(2-b\) and \(2-c\) for the new parameters. At the endpoints
of the parameter interval alternate points are midpoints, leaving a
parallelogram. In the interior this is a genuine convex octagon.
Therefore \(\widehat K^\circ\in\ex\) by the equal-time characterization
above. Taking convex hulls preserves the Hausdorff estimate, so
\[
 (1-\eps)K\subseteq\widehat K\subseteq(1+\eps)K,\qquad
 \eps\lesssim\sqrt\delta.
\]
Indeed the support functions differ by at most the Hausdorff error and
\(h_K\ge r\) on the unit circle. Apply polarity and take
\(P=(1-\eps)\widehat K^\circ\). This yields
\begin{equation}\label{coarse}
               P\subseteq B\subseteq(1+C\sqrt\delta)P,\qquad P\in\ex .
\end{equation}
For larger \(\delta\) a maximum-determinant inscribed diamond suffices,
since the disk is contained in twice that diamond.

For arbitrary \(B\), normalize \(K\) once and approximate \(B\) from
inside by the symmetric polygons of Section~\ref{sec:sum}. Their Hausdorff
convergence and a common inner radius give relative inclusions with factors
tending to 1, also for their polars. The deficits converge by monotonicity
and homogeneity of each factor. Restore polar area 1 by dilations tending
to the identity. The preceding argument uses only the fixed radii bounds.
For small deficits, the comparison polygons have a convergent subsequence
in \(\ex\) by the explicit projection above. Their two basis vectors are
bounded with determinants bounded below, their new parameter lies in
\([1,2]\), and the final scale stays bounded away from 0 and infinity.
Passing to the limit in the inclusions proves \eqref{coarse}. In
particular, \(\delta=0\) forces \(B\in\ex\).

\section{Linear stability}\label{sec:linear}
We now show that the square root in \eqref{coarse} can be removed.
The main difficulty is uniformity when two consecutive model vertices
approach one another. We keep all eight slots and use support functions
on the corresponding pieces of the polar boundary.

\begin{prop}\label{improve}
Suppose \(P\subseteq B\subseteq(1+d)P\) with \(P\in\ex\) and \(d>0\)
sufficiently small. Then some \(P'\in\ex\) satisfies
\[
          P'\subseteq B\subseteq\big(1+C(\delta+d^{4/3})\big)P' .
\]
\end{prop}

\subsection{Coordinates and a quadrature inequality}
Each \(P\in\ex\) has a linear image of the following form, with repeated
labels allowed in the parallelogram case.
\begin{equation}\label{model}
 \begin{gathered}
 y_0=(1,0),\qquad y_1=(u,v),\qquad
 y_2=(0,1),\qquad y_3=(-v,u),\qquad y_{i+4}=-y_i,\\
 u,v\ge0,\qquad u^2+v^2=1,\qquad P=\conv\{y_0,\ldots,y_7\}.
 \end{gathered}
\end{equation}
In fact, send two alternate vertices among four consecutive ones to
the positive coordinate vectors. Write
\(y_1=(u,v),\,y_3=(-w,t)\), with positive coordinates \(u,v,w,t\)
in the indicated signs. The four values of \(F\) on the ordered triples
\(012,023,013,123\) are
\begin{equation}\label{fourvalues}
 1+u+v,\qquad 1+w+t,\qquad v+t+ut+vw,\qquad u+w+ut+vw .
\end{equation}
Each is the area remaining after deleting one opposite pair. They are
equal by \eqref{ear}. Subtraction gives \(w=v,\ t=u,\ u^2+v^2=1\).
Conversely a direct calculation in \eqref{model} gives the common edge
determinant \(s-1\) with \(s=u+v\). For \(uv=0\) the model is the diamond.
Put
\[
 D_0=D(P)=1+s,\qquad \area P=2s,\qquad \area{P^\circ}=8/D_0 .
\]

The polar edge corresponding to slot 0 is parametrized by
\begin{equation}\label{cone}
 N_0(\lambda)=(1-\lambda)\left(1,\frac{-u}{1+v}\right)
                  +\lambda\left(1,\frac{v}{1+u}\right),\qquad 0\le\lambda\le1 .
\end{equation}
Transport this segment to each slot by the quarter-turn and the
reflection exchanging \(y_0,y_1\). These symmetries act on slot indices
by \(i\mapsto i+2\) and \(i\mapsto1-i\) modulo 8. The resulting
\(N_i\), \(0\le i<4\), and their negatives tile the boundary of \(P^\circ\).
At coalescing slots they split a polar edge into two segments, as given
by the limit in \eqref{cone}. Each segment has absolute endpoint
determinant
\begin{equation}\label{normalL}
          L=\frac{u}{1+v}+\frac{v}{1+u}=\frac{2}{D_0}.
\end{equation}
In particular its two endpoint normals remain uniformly independent.

At \(y_0\), the gradients with respect to that slot of \(F\) on the
triples \(012,023,013\) are respectively
\[
       (1+v)N_0(0),\qquad (1+u)N_0(1),\qquad sN_0(v/s).
\]
The same list applies at each slot with its own \(N_i\), up to order.
Indeed, for \(uv>0\) the ordered expression \(F\) locally equals the
sum of the three absolute pair determinants, which is unchanged by the
model symmetries and by changing signs to restore representatives.
The gradient formulas extend to \(uv=0\) by continuity of the polynomials.

Define a quadrature rule for continuous functions on \([0,1]\) by
\[
          Qf=\frac{(1+v)f(0)+(1+u)f(1)+s f(v/s)}{2D_0}.
\]
The weights have sum 1 and barycenter \(1/2\).
For a continuous convex \(f\) with chord \(\ell\), the concave
nonnegative function \(\ell-f\) has integral at least half its maximum,
by the two line segments from a point of maximum to the endpoints.
The weight at the third node is \(s/(2D_0)<1/3\), since \(s\le\sqrt2\).
As \(Q\) integrates affine functions exactly, this proves
\begin{equation}\label{quad}
              Qf-\int_0^1 f \ \ge\ \tfrac16\|\ell-f\|_\infty .
\end{equation}

\subsection{A uniform local estimate}
Use the coordinates \eqref{model} for the inclusions of
Proposition~\ref{improve}. Set \(f_i(\lambda)=h_B(N_i(\lambda))-1\),
where \(h_B\) is the support function. Then \(0\le f_i\le d\).
In the sector parametrized by \(N_i\), the polar radius vector is
\(N_i/(1+f_i)\). Integrating area on rays, or using the Jacobian of
\((r,\lambda)\mapsto rN_i(\lambda)\), gives
\[
           \area{B^\circ}=L\sum_{i=0}^3\int_0^1 (1+f_i)^{-2}.
\]
Here opposite sectors have been paired.

Set \(\tau=d^{1/3}\) and
\[
 B_i=B\cap\overline{\mathbb B}(y_i,C_0d/\tau),
 \qquad g_i(\lambda)=h_{B_i}(N_i(\lambda))-1
\]
for a sufficiently large absolute \(C_0\). We have \(0\le g_i\le f_i\)
since \(y_i\in B_i\), and these continuous convex functions agree on
\([\tau,1-\tau]\). Indeed, at a maximizer \(x\) of the full support the two
endpoint pairings with \(x-y_i\) are at most \(d\), and their convex
average is nonnegative. Each is therefore at least \(-d/\tau\).
The uniform determinant bound \eqref{normalL} forces \(x\in B_i\).
Thus \(\int_0^1\abs{f_i-g_i}\le2d\tau\), whence
\begin{equation}\label{polarlinear}
             \area{B^\circ}=4L-2L\sum_i\int_0^1 g_i+O(d^{4/3}).
\end{equation}

For each of the four ordered triples \(J\) in \eqref{fourvalues}, let
\(A_J\) be the sum of the three support gains at its gradient directions.
Explicitly, a gradient \(cN_i(\lambda)\) contributes \(c g_i(\lambda)\).
Take separately maximizing points in the corresponding \(B_i\)'s.
Since \(F\) is quadratic, its value at these points is
\(D_0+A_J+O((d/\tau)^2)\). Every such signed triple is bounded by
\(D(B)\). Consequently
\[
 e_J=D(B)-D_0-A_J\ge-Cd^{4/3},\qquad
              \sum_J A_J=2D_0\sum_i Qg_i .
\]
By inclusion \(D(B)=D_0+O(d)\).
Multiplying \eqref{polarlinear} by \(D(B)\), using \(LD_0=2\), yields
\begin{equation}\label{defect}
 \delta=L\sum_J e_J+
        4\sum_i\left(Qg_i-\int_0^1 g_i\right)+O(d^{4/3}).
\end{equation}
Write \(\eta=\delta+d^{4/3}\). By \eqref{quad} and \eqref{defect},
\(\abs{e_J}\lesssim\eta\), and every \(g_i\) is uniformly within
\(O(\eta)\) of its chord.

Choose \(x_i\in B_i\) attaining \(g_i(1/2)\).
The affine function \(\langle N_i(\lambda),x_i-y_i\rangle\)
lies below \(g_i\) and touches it at \(1/2\). Its endpoint gaps from
the chord are nonnegative and sum to at most \(O(\eta)\), so its
error from \(g_i\) is \(O(\eta)\) throughout the interval.
The same representatives now work in all four tests, giving
\begin{equation}\label{nearactive}
                  F(x_i,x_j,x_k)=D(B)+O(\eta)
                      \quad(0\le i<j<k\le3).
\end{equation}

\subsection{Recovering the body from four tests}
Use \(x_0,x_2\) as basis. This change of coordinates and its inverse are
uniformly bounded, with positive determinant close to 1. Formula
\eqref{nearactive} continues to hold in the new coordinates with \(D(B)\)
evaluated there. Write \(x_1=(p,q),\ x_3=(-r,t)\).
The differences in \eqref{fourvalues} give
\[
           r=q+O(\eta),\quad t=p+O(\eta),\quad p^2+q^2=1+O(\eta).
\]
Also \(p,q\ge-O(\eta)\). Exchanging \(x_1\) with \(x_2\) or \(x_0\)
in the first triple changes \(F\) by \(-2p\) or \(-2q\), and the resulting
signed triple still cannot exceed \(D(B)\).
Clip negative components to zero and normalize the resulting vector to
unit length. This gives a model with vertices \(z_i\) within \(O(\eta)\)
of \(x_i\). Write \(Z\) for its hull. Then \(D(Z)=D(B)+O(\eta)\).
Since \(Z\) contains the coordinate diamond, comparison of support functions
gives
\((1-C\eta)Z\subseteq\conv\{\pm x_i\}\subseteq B\).

For the converse inclusion, extend the labels by negation and test
\(F(x,x_{i+2},x_{i+3})\le D(B)\) for arbitrary \(x\in B\).
Replacing the last two slots by \(z\)'s changes the value uniformly by
\(O(\eta)\). We obtain
\[
       [x,z_{i+2}+z_{i+3}]
       \ \le\ D(Z)-[z_{i+2},z_{i+3}]+O(\eta)
                       \qquad (0\le i<8).
\]
With zero error these are the supporting half-planes on the edges
\((z_i,z_{i+1})\) of \(Z\). Both endpoints give equality by the cyclic
triple identities, and the origin lies on the inner side. At repeated
slots the extra inequalities are redundant and all actual edges remain.
The unperturbed right sides are at least 1. Thus
\(B\subseteq(1+C\eta)Z\). Rescaling \(Z\) and undoing the changes of
coordinates proves Proposition~\ref{improve}.

\subsection{All vertex budgets and optimal order}
Starting at \(d=O(\delta^{1/2})\) in \eqref{coarse}, three applications
of the proposition give exponents \(2/3,\ 8/9,\ 1\).
For large deficits use the maximum-determinant diamond again.
Thus \(d_{\ex}(B)\lesssim\delta\). For any comparison \(P\) with
inclusion factor \(1+d\), monotonicity and homogeneity give
\[
                  \delta\le\Delta_6\le 8\big((1+d)^2-1\big).
\]
Taking infima, using \(d_{\ex}\le1\), proves the first comparison in
Theorem~\ref{stab}.

For \(n\ge7\), take the preceding comparison with \(d\lesssim\Delta_n(B)\).
In model coordinates, deleting one vertex from \(P\) gives
\(H_n(P)\ge D_0+(s-1)/2\), also true at the diamond.
For small \(\Delta_n(B)\),
\[
 \frac{4(s-1)}{1+s}\le\Delta_n(P)
    \le(1+d)^2(8+\Delta_n(B))-8\lesssim\Delta_n(B).
\]
The coordinate diamond lies in \(P\), which lies in \(s\) times the
diamond. This gives \(d_{\para}(B)\lesssim\Delta_n(B)\) with an
absolute constant. For larger deficits \(d_{\para}\le1\) suffices.
The reverse bound follows by comparison with any admissible
parallelogram. If \(\Delta_n(B)=0\), then \(B\in\ex\) by the six-vertex
case and \(s=1\) by the one-vertex deletion bound. This proves
Theorem~\ref{stab}.

The linear order cannot be improved. Take the centrally symmetric hexagon
generated by the three pairs
\(\pm(1,0),\ \pm(0,1),\ \pm\frac{1+\eps}{2}(1,1)\),
where \(0<\eps<1\). Its area, \(D\), and every \(H_n\) for \(n\ge6\)
equal \(2+\eps\). The polar is the square clipped by
\(\abs{x+y}\le2/(1+\eps)\), of area
\(4-4\eps^2/(1+\eps)^2\). All deficits are
\(4\eps/(1+\eps)^2>0\) and tend to zero, so the reverse comparisons
exclude every larger exponent.

\section{Verification and scope}\label{sec:verify}
The proof of Theorem~\ref{main} uses the finite certificate of Lemma~\ref{finite}.
The formal version is checked with Lean 4.36.0 and a pinned Mathlib.
The \href{https://github.com/DamienHarry/six-vertex-mahler/blob/v1.1.0/Lean/Check.lean}{entry file}
requests 16 axiom reports and identifies the geometric objects.
The final example expands the supremum and the polar in standard
coordinates. A compact guide to the main declarations follows.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration in \ttt{Hex} & Mathematical content\\
\midrule
\ttt{polygon\_maximum} & Attainment for all vertex budgets\\
\ttt{Table.finite\_claim} & The two score inequalities\\
\ttt{valid\_table} & Weighted sum for every number of edges\\
\ttt{symmetric\_hexagon} & A symmetric witness with at most six points\\
\ttt{triangle\_witness} & The signed double-area lower bound\\
\ttt{Triangle.area}, \ttt{triangle\_minimum} & Triangle area and minimum \(4/\pi\) for \(n=3\)\\
\ttt{conjecture\_one} & The conjectured product and parallelogram case\\
\ttt{holmes\_thompson\_minimum} & The minimum \(8/\pi\) for every \(n\ge6\)\\
\ttt{Table.strict\_cluster} & The additional inequalities \eqref{strict}\\
\bottomrule
\end{tabular}
\end{center}

The formal argument uses finite spanning samples and an area lower bound
by disjoint fans. It uses finite probabilities for rounding and directly
checks the integer identities, including repeated indices. It proves the triangle area formula by bisecting a square and applying a
linear map. The identification of \(D(B)\) with the maximum area of a hull
of three antipodal pairs is proved in the paper.
The equality classification beyond parallelograms, the
analytic steps of Theorem~\ref{stab} and the lattice-covering
interpretation are mathematical arguments outside the Lean proof.

The kernel evaluates the finite certificate on the tabulated integers. Neither the search software
nor the three Python implementations enter the Lean proof.
A clean modular rebuild and a single-file check importing only Mathlib
were performed separately. The
\href{https://github.com/DamienHarry/six-vertex-mahler/blob/v1.1.0/VERIFY.md}{verification guide}
gives the commands for both builds. The transitive axiom reports for the main
results contain only \ttt{propext}, \ttt{Classical.choice} and
\ttt{Quot.sound}. The two alternative arithmetic checks subdivide the
space of ordered positions into \(13\,824\) cells, each with four
rounding outcomes. The 20 unordered triples per cell include repetitions.
One implementation uses direct coefficients and another uses finite
differences of the homogeneous cubic. The latter tests both pairings.
Their coefficients are scaled by four relative to \eqref{scores}.
Overlapping cells account for the higher counts.

\appendix
\section{Integer data and a replication recipe}\label{app}
\begingroup\small\setlength{\parskip}{.5pt}
The following two tables suffice to verify the finite lemma. No rounding
of the displayed integers is intended. A common positive rescaling of both
tables preserves the two signs. The specified lower bound in
\eqref{strict} refers to the exact scale printed here.

\subsection*{Phase masses}
For each \(d\), the two lines list \(p_{d,m}\) for \(m=0,\ldots,3\)
and \(m=4,\ldots,7\). Each line begins with its row and initial column.
Use \eqref{mass} to add the reflected value. The least row sum before
reflection is \(489\,982\,035\,392\,640\).
\begin{center}
\setlength{\tabcolsep}{4.5pt}
\fontsize{9}{10.7}\selectfont\ttfamily
\begin{tabular}{@{}rr rrrr@{}}
\toprule
$d$ & $m$ & $p_{d,m}$ & $p_{d,m+1}$ & $p_{d,m+2}$ & $p_{d,m+3}$\\
\midrule
0 & 0 & 1738838686576320 & 0 & 65729297430720 & 0\\
0 & 4 & 0 & 0 & 0 & 0\\
\addlinespace[2.1pt]
1 & 0 & 0 & 0 & 0 & 113532422834880\\
1 & 4 & 376449612557760 & 0 & 0 & 0\\
\addlinespace[2.1pt]
2 & 0 & 1613355482390400 & 472055863366080 & 1081545712269120 & 0\\
2 & 4 & 286818752424960 & 0 & 0 & 1302635167263360\\
\addlinespace[2.1pt]
3 & 0 & 1093496493620160 & 298769533776000 & 3644988312067200 & 0\\
3 & 4 & 651317583631680 & 17926172026560 & 0 & 5515285593504960\\
\addlinespace[2.1pt]
4 & 0 & 6877674667523520 & 1595429310363840 & 0 & 0\\
4 & 4 & 0 & 1852371109411200 & 0 & 15565892709729600\\
\addlinespace[2.1pt]
5 & 0 & 14113872775578240 & 2348328535479360 & 1840420328060160 & 2384180879532480\\
5 & 4 & 0 & 9467148480904800 & 2928205543788000 & 4642878554879040\\
\addlinespace[2.1pt]
6 & 0 & 13649516121931200 & 0 & 3937782455167680 & 0\\
6 & 4 & 5336023873239360 & 0 & 14418524938466880 & 0\\
\addlinespace[2.1pt]
7 & 0 & 14175528294372480 & 2270598983864064 & 3585234405312000 & 1505798450231040\\
7 & 4 & 2390156270208000 & 2240771503320000 & 0 & 11666169808469568\\
\addlinespace[2.1pt]
8 & 0 & 0 & 4009487143273920 & 3178907839376640 & 2981719947084480\\
8 & 4 & 0 & 3973634799220800 & 1906149625490880 & 32792944027253760\\
\addlinespace[2.1pt]
9 & 0 & 14878722782044800 & 0 & 2557467209122560 & 1446044543475840\\
9 & 4 & 4511094599409720 & 6357815678753280 & 3322317215589120 & 22700509176300480\\
\addlinespace[2.1pt]
10 & 0 & 8700168823557120 & 11568356347806720 & 10803506341340160 & 2461860958314240\\
10 & 4 & 1900174234815360 & 5473457858776320 & 5628818016339840 & 10319499696623040\\
\addlinespace[2.1pt]
11 & 0 & 10275711085523520 & 3694783234363200 & 11108251265791680 & 11215808297951040\\
11 & 4 & 4953598870006080 & 3264555105725760 & 4732509415011840 & 10934964936201600\\
\addlinespace[2.1pt]
12 & 0 & 22377838079822400 & 0 & 7499115297777600 & 0\\
12 & 4 & 11168005172546880 & 0 & 7499115297777600 & 11209832907275520\\
\bottomrule
\end{tabular}
\end{center}

\intro{Independent implementation}
Use arbitrary-precision signed integers. At each retained triple of rows
compute \eqref{atomic} for each of
\[
       01\mid23,\quad 23\mid01,\quad
       03\mid12,\quad 12\mid03,\quad
       02\mid13,\quad 13\mid02.
\]
For the four distinct slots one has
\(G_c(i;k,l)=2g_{d_{ik}(c),d_{il}(c)}\). Include
\(24\) on backward steps, even if the rounded positions agree.
Add the two other cyclic choices of rows in each directed pairing.
The last two entries of this list contribute to both scores, the first
two only to \(\pp\), and the middle two only to \(\qq\).
For the extra test \eqref{strict} use the same formula for \(\qq\)
with the indicated repeated rows.

\endgroup
\clearpage
\subsection*{Correction table}
The entries are \(g_{x,y}\) with \(x\le y,\ x+y<24\). Each line
starts at the indicated \(y\) and lists consecutive columns.
Blank cells at the ends of lines are outside this part of the table.
Fill the remaining entries by \(g_{x,y}=g_{y,x}=-g_{24-x,24-y}\).
In particular the antidiagonal \(x+y=24\) is zero.
\begin{center}
\setlength{\tabcolsep}{4.5pt}
\fontsize{9}{10.7}\selectfont\ttfamily
\begin{tabular}{@{}rr rrrr@{}}
\toprule
$x$ & $y$ & $g_{x,y}$ & $g_{x,y+1}$ & $g_{x,y+2}$ & $g_{x,y+3}$\\
\midrule
0 & 0 & 0 & 148637843053560000 & -3662914484093760 & 58696262605632960\\
0 & 4 & 7779958659527040 & 3812299250981760 & 5083063091265600 & 6519151226992320\\
0 & 8 & 13528284489377280 & -2844285961547520 & -3035498463164160 & -1314585948614400\\
0 & 12 & 0 & 2115288299134080 & 6005267628897600 & 8461153196536320\\
0 & 16 & 12136018461981120 & -5814055127280960 & -5083063091265600 & -3483652763828160\\
0 & 20 & -1613355482390400 & 53718762172924800 & -11126177437818240 & 145196018024460480\\
\addlinespace[2.1pt]
1 & 1 & -138270540231532800 & 7797884831553600 & 28096286956295040 & 17878368901155840\\
1 & 5 & 3919856283141120 & 4111068784757760 & 5425654733372160 & 7791909440878080\\
1 & 9 & -1111422665646720 & -3764496125577600 & -1457995324826880 & 11950781351040\\
1 & 13 & 1499823059555520 & 4230576598268160 & 8491030149913920 & 8700168823557120\\
1 & 17 & -3615111358689600 & -5581014890935680 & -4159459400060160 & -1889740966988280\\
1 & 21 & 13110007142090880 & 24188381454504960 &  & \\
\addlinespace[2.1pt]
2 & 2 & 10970817280254720 & -11753593458747840 & 5043229730138880 & 4421789099884800\\
2 & 6 & 4607026210825920 & 5751974315707200 & 3059400025866240 & 6638659040502720\\
2 & 10 & 3094136232192640 & 2194283470752960 & 2635147287904320 & 3806323860306240\\
2 & 14 & 6734265291311040 & 9602452815560640 & 8252014522893120 & 2670999631957440\\
2 & 18 & -4690681680283200 & -3196834011403200 & -3137080104648000 & -2575393381149120\\
\addlinespace[2.1pt]
3 & 3 & -43052689817121600 & -6566954352396480 & 5831981299307520 & 6560978961720960\\
3 & 7 & 8377497727079040 & 4738484805687360 & 1691035561172160 & 3268538699509440\\
3 & 11 & 3411948075721920 & 5294196138510720 & 7289976624134400 & 9996828600144960\\
3 & 15 & 12392960261028480 & 8102629756005120 & -1457995324826880 & 1003865633487360\\
3 & 19 & -2181017596564800 & -1965903532246080 &  & \\
\addlinespace[2.1pt]
4 & 4 & -2862212133574080 & 3806323860306240 & 6315987944024640 & 8257989913568640\\
4 & 8 & 1366907427808265 & -149384766888000 & 1398241418071680 & 2831522473567200\\
4 & 12 & 7266075061432320 & 9243929375029440 & 11269586814030720 & 15404557161490560\\
4 & 16 & 8676267260855040 & -1744814077251840 & -1326536729965440 & 591563676876480\\
\addlinespace[2.1pt]
5 & 5 & 478031254041600 & 4929697307304000 & 6668535993880320 & 4834091056495680\\
5 & 9 & -764850006466560 & 1308610557938880 & 3111820615733760 & 5740558594985088\\
5 & 13 & 11640061035912960 & 12165895415358720 & 16862552486317440 & 9692083675693440\\
5 & 17 & -2459869161422400 & -1714937123874240 &  & \\
\addlinespace[2.1pt]
6 & 6 & 836554694572800 & 5136460254253440 & 3328292606264640 & 567662114174400\\
6 & 10 & 920210164030080 & 3579404598756000 & 5397679392033600 & 5988809150932608\\
6 & 14 & 12990499328580480 & 19596212380215870 & 10152188757708480 & -1284708995236800\\
\addlinespace[2.1pt]
7 & 7 & 991914852136320 & 1894198844139840 & -1201053525779520 & 746923834440000\\
7 & 11 & 3513529717205760 & 5070536415211680 & 6285296750261760 & 7976246979385104\\
7 & 15 & 15069935283661440 & 8299817648297280 &  & \\
\addlinespace[2.1pt]
8 & 8 & -812653131870720 & -2724778148037120 & -4852017228522240 & -2718802757361600\\
8 & 12 & 1529700012933120 & -788751569168640 & 1075570321593600 & 4338133630427520\\
\addlinespace[2.1pt]
9 & 9 & -1183127353752960 & -2796482836143360 & -5067131292840960 & -5359925435941440\\
9 & 13 & -5174688325000320 & -2629171897228800 &  & \\
\addlinespace[2.1pt]
10 & 10 & -585588286200960 & -2049559001703360 & -4117044175433280 & -3417923466397440\\
\addlinespace[2.1pt]
11 & 11 & -454129691339520 & -1780666421304960 &  & \\
\bottomrule
\end{tabular}
\end{center}

\noindent\small
The byte-level SHA-256 digest of the accompanying \ttt{certificate.json}
is printed below. The mathematics uses the integers, independently of
how they are serialized.
\par\smallskip\noindent
{\fontsize{8.3}{10}\selectfont\ttfamily ac6b9e261a55b46d6ffc3d39e2ab2039d315c42808fd3c347a2f3aa8570ff861}

\clearpage
\section{A smaller alternative certificate}\label{small}
\begingroup
\small
The following variant proves the same bound with three-digit entries.
Halve the unit counts in Sections~\ref{sec:geometry}--\ref{sec:sum}.
Use \(t_i=12s_i\), directed differences modulo 12 with the same tie
conventions, residual \(r=6-d\), four phases modulo 4 and three blocks
of length 4. In \eqref{mass} orient the anchor to distance at most 6.
Use the tables below. The correction still has indices from 0 to 24.
Its argument now adds the lifts from \emph{two} rounded rows. Put
\begin{align*}
 G_{bc}(i;k,l)&=\sum_{\sigma\in\{-,+\}}
 g_{d^\sigma_{ik}(b)+d^\sigma_{ik}(c),\, d^\sigma_{il}(b)+d^\sigma_{il}(c)},\\
 L_{abc}(ij\mid kl)
 &=r_{ij}(a)r_{ij}(b)h(c_k,c_l)-36J(c_i,c_j,c_k,c_l)\\
 &\qquad +6r_{ij}(a)\big(G_{bc}(i;k,l)-G_{bc}(j;k,l)\big).
\end{align*}
Form the same cyclic sum and scores. The cyclic correction is symmetric
because \(G_{bc}=G_{cb}\). Its sum vanishes by averaging over \(a\) with
\(b,c\) fixed. Exchanging tied slots changes both lifts together, giving
the same averaging argument as in \eqref{sorted}. Thus
\eqref{expectation} holds with 36 and energy
\(\sum C_{ij}(36-r_{ij}^2)=576/A\), giving \(72D(B)\ge576/A\).

Enumerate as in Lemma~\ref{finite} with \(z\le12\). The \(9\,139\) triples
give \(18\,278\) nonnegative scores with 272 zeros and least positive
value 4. For the extra tests, alignment now means multiples of 3.
Require the folded row \((0,0,3j,3j)\) to be coordinatewise comparable
to the tested row as well as within one unit. All realizable pairs have
this property. The 43 pure and 27 mixed tests give respective minima
912 and 112. The strict comparison therefore works after rescaling time.
As in Appendix~\ref{app}, extend by symmetry and negative reflection.
The program \ttt{check12.py} and the standalone Lean file
\ttt{Twelve.lean} check the finite inequalities.
\begin{center}
\setlength{\tabcolsep}{3.4pt}
\fontsize{9}{10.4}\selectfont\ttfamily
\begin{tabular}{@{}r@{\hskip11pt}rrrr@{\hskip28pt}r@{\hskip11pt}rrrr@{}}
\toprule
$d$ & $p_{d,0}$ & $p_{d,1}$ & $p_{d,2}$ & $p_{d,3}$ & $d$ & $p_{d,0}$ & $p_{d,1}$ & $p_{d,2}$ & $p_{d,3}$\\
\midrule
0 & 172 & 1 & 1 & 172 & 4 & 774 & 310 & 310 & 774\\
1 & 1 & 463 & 101 & 463 & 5 & 372 & 498 & 220 & 498\\
2 & 8 & 8 & 304 & 304 & 6 & 450 & 450 & 450 & 450\\
3 & 90 & 231 & 90 & 801 &  &  &  &  & \\
\bottomrule
\end{tabular}\par\medskip
\begin{tabular}{@{}rr@{\hskip12pt}rrrrrrrrrrrr@{}}
\toprule
$x$ & $y$ & \multicolumn{12}{c}{$g_{x,y},g_{x,y+1},\ldots$}\\
\midrule
0 & 0 & 0 & -54 & 101 & 214 & 263 & 274 & 498 & 440 & 161 & 169 & 128 & -4\\
0 & 12 & 0 & 64 & 157 & 133 & 222 & 116 & -498 & -308 & -313 & -288 & -276 & -112\\
1 & 1 & 62 & 113 & 114 & 91 & 281 & 331 & 210 & 252 & 133 & 0 & 149 & 18\\
1 & 13 & 100 & 162 & 300 & 303 & 302 & -423 & -244 & -153 & -117 & -71 &  & \\
2 & 2 & 28 & -70 & 10 & 100 & 145 & -65 & -117 & -226 & -51 & 110 & 72 & 103\\
2 & 14 & 200 & 277 & 307 & -2 & -161 & -39 & -6 & 62 &  &  &  & \\
3 & 3 & 27 & 104 & 110 & 124 & 31 & -3 & 33 & 153 & 70 & 201 & 140 & 214\\
3 & 15 & 313 & 317 & 165 & -70 & -111 & -60 &  &  &  &  &  & \\
4 & 4 & 67 & 2 & 212 & 117 & -7 & -38 & 133 & 119 & 220 & 299 & 278 & 305\\
4 & 16 & 318 & 74 & 52 & -65 &  &  &  &  &  &  &  & \\
5 & 5 & 121 & 256 & 90 & -25 & -21 & 141 & 101 & 218 & 286 & 322 & 283 & 301\\
5 & 17 & 150 & -40 &  &  &  &  &  &  &  &  &  & \\
6 & 6 & 171 & 39 & -120 & 2 & 48 & 1 & 72 & 110 & 370 & 381 & 248 & 36\\
7 & 7 & 4 & -7 & -56 & 28 & 69 & 195 & 184 & 508 & 139 & -44 &  & \\
8 & 8 & -14 & -50 & 49 & 151 & 159 & 193 & 389 & 104 &  &  &  & \\
9 & 9 & -54 & 3 & -71 & -40 & 41 & 214 &  &  &  &  &  & \\
10 & 10 & -107 & -191 & -128 & -32 &  &  &  &  &  &  &  & \\
11 & 11 & -58 & -4 &  &  &  &  &  &  &  &  &  & \\
\bottomrule
\end{tabular}
\end{center}

\endgroup

\clearpage
\section{An equal-sector construction and its stability}\label{app:sectors}
The sharp lower bound for an inscribed hexagon persists if its vertices
must be contacts at six rays cutting the polar into equal areas. The
constraint can reduce the maximum, yet it preserves every equality body
and the optimal order of stability.

\ttl{The construction theorem}
Let $B=-B$ be a convex planar body with nonempty interior, $K=B^\circ$ its polar and $A=|K|$ the area of the polar. There are six successive boundary points of $K$,
\[
u_0,u_1,u_2,-u_0,-u_1,-u_2,
\]
whose consecutive rays from the origin cut $K$ into six sectors of area $A/6$ each. One can choose contacts $a,b,c$ in $B$ with
\[
\langle a,u_0\rangle=\langle b,u_1\rangle=\langle c,u_2\rangle=1
\]
such that, for $P=\operatorname{conv}\{\pm a,\pm b,\pm c\}$ and $T=\operatorname{conv}\{a,c,-b\}$,
\[
A|P|=2A|T|\ge8.
\]
Contacts may repeat or be opposite. Both lower bounds are sharp by the parallelogram case. For a polygon with $N$ genuine vertices in cyclic order one can maximize $|P|$ under the equal-sector constraint and find attaining vertex contacts with $O(N)$ real arithmetic operations and comparisons, using $O(N)$ storage. Rational input requires no extraction of roots. This operation count does not bound the bit complexity of rational arithmetic.

\begin{center}
\includegraphics[width=.94\linewidth]{sectors.pdf}
\end{center}
\noindent\small\textbf{An equality case.} The three polar points $u,v,w$ (that is, $u_0,u_1,u_2$) correspond to
$a,b,c$ in order. The opposite points complete the sectors and the inscribed
hexagon. Its alternating triangle has area $6/5$ and is shown dashed.\normalsize
\medskip\noindent
We use the cut certificate of Section~\ref{sec:cert} and the global
estimate in Section~\ref{sec:global}. The following arguments, including
the constrained algorithm and its stability estimate, are separate from
the formal proof of Theorem~\ref{main}.
\phead{I.1}{From integer cuts to equal sectors}
Use $N=2m$ and label vertices $v_i$ counterclockwise with $v_{i+m}=-v_i$. Denote by $y_i$ the vertex of $K$ supporting the edge $v_i v_{i+1}$, so $y_i=Rz_i$ in Section~\ref{sec:geometry}. Write $[x,y]$ for the determinant and put
\[
T_0=0,\quad T_{i+1}=T_i+[y_i,y_{i+1}],\quad T_{i+m}=T_i+A.
\]
These are strictly increasing doubled sector areas. A ray at parameter $q$ with $T_{j-1}<q\le T_j$ meets the boundary on the edge $y_{j-1}y_j$ and has contact $v_j$. The point on this edge has affine interpolation fraction $(q-T_{j-1})/(T_j-T_{j-1})$, since determinant with the first endpoint is linear. At a vertex use the edge just traversed. Extend everything by periodicity with the stated signs.

The labels rounded in Section~\ref{sec:cert} have real positions $24T_i/A$. For the common offset $U$ and phase $p$, a label is in the block with integer positions $p+1,\ldots,p+8$ precisely when its real position lies in $[p+1-U,p+9-U)$, modulo 24. The other two blocks follow by translating by 8 and 16. Consequently in doubled sector area the three boundaries have the form
\[
q,\quad q+A/3,\quad q+2A/3\pmod A.
\]
The first edge in each block starts at the corresponding contact, since at a boundary the lower endpoint of the block is included. An empty block contributes a repeated starting vertex. After lifting the indices to one half-turn, call the three contacts $a,b,c$. The block-sum identity in Section~\ref{sec:geometry} gives
\[
\tfrac12\operatorname{cut}=[a,b]+[b,c]+[a,c]=[c-a,-b-a].
\]
This is the area of $P$ and twice the area of $T$. The statements still hold when $b=c$ or $c=-a$, by dropping a zero edge. Section~\ref{sec:sum} guarantees a realized cut with $144\operatorname{cut}\ge2304/A$, which gives the assertion. As each time increment $A/3$ represents ordinary area $A/6$, the sector claim follows too.

\ttl{A sweep over half the vertices}

Increase all three boundaries together until one first coincides with a $T_i$. If there is already a coincidence, stay there. No contact changes at the limiting value, by the left-open, right-closed convention for the choice of a contact. Relabel the boundaries cyclically to start there. Moving from $(a,b,c)$ to $(b,c,-a)$ preserves the signed determinant sum, as does negating all three contacts.

It follows that the construction can simply try $q=T_i$ for $0\le i<m$. Take the least $j,k$ satisfying
\[
T_j\ge T_i+A/3,\qquad T_k\ge T_i+2A/3.
\]
Then $i<j\le k\le i+m$. Both pointers $j,k$ are nondecreasing throughout the scan, and neither reaches $2m$. The choice $a=v_i,b=v_j,c=v_k$ already suffices to find a witness when maximized over these starts.

For the full constrained maximum, at a polar vertex $y_l$ either endpoint of the contact edge $v_l v_{l+1}$ must be considered. Away from the vertices the contact is unique. The determinant sum is affine in each contact separately, so the maximum on the product of the three allowed faces is attained at endpoints. Their cyclic order is preserved, allowing repetitions. At each event examine all combinations, at most eight. This covers every possible maximum. Between consecutive events the contacts are constant and also available at the closing event. The procedure uses exact comparisons throughout.

\phead{I.2}{Limits and an explicit gap}
Approximate $B$ from within by increasing symmetric polygons $B_\ell$ with dense union, starting with a nondegenerate diamond. Put $K_\ell=B_\ell^\circ$. These compact sets decrease to $K$. In particular their areas tend to $A$. Choose a convergent subsequence of the three contacts and three polar points, all in the fixed compact sets $B$ and $K_1$. The limits belong respectively to $B$ and $K$ and retain the three dot products by continuity. The polar points are therefore nonzero boundary points.

The sector property passes to the limit. In detail, lift the first angle to $[0,2\pi]$ and the next two in increasing order up to the opposite ray. Pass to a further subsequence of these bounded angles. Each angular gap is bounded below by $A/(3R^2)$, since all $K_\ell$ lie in some radius-$R$ disk and a wedge of angle $\beta$ in that disk has area $\beta R^2/2$. On the complement of the limiting boundary rays the sector indicators converge almost everywhere, and the enclosing disk gives domination. Thus all six limiting sectors have area $A/6$.

The six contact points retain weak cyclic order and lie on the boundary of $B$. To see that hull area converges even in a degeneracy, let $\epsilon_\ell$ be the largest displacement of the labeled vertices from their limits. Each hull lies within the closed $\epsilon_\ell$-neighborhood of the other. The signed area formula for their cyclic lists converges to $[a,b]+[b,c]+[a,c]$, since the order can acquire repetitions or collinear triples without changing its meaning. Equivalently, the determinant bound ensures a nondegenerate alternating triangle in the limit, so its symmetric hull contains a disk centered at the origin of positive radius. For this full-dimensional limit, uniform convergence of support functions implies convergence of areas by relative inclusions. The triangle determinant converges directly. This proves the assertion.

\ttl{An example with a smaller constrained maximum}
Consider the polygon with first four vertices $(-8,7),(-6,-6),(7,-9),(8,-9)$, followed by their negatives. Direct calculation gives $A=337/8640$ and the first four normalized times $T_i/A$ equal to $0,163/337,193/337,313/337$. Their residues modulo $1/3$ are distinct. Thus at most one of the three contacts is ambiguous, and either endpoint choice gives the value from one of the adjacent open intervals. The one-sided choices at the four starts give areas $208,204,207,204$. The constrained maximum is 208. This gives product $4381/540>8$ while the choice of area 204 fails. Deleting vertices 3 and 7 gives area 209, the unrestricted maximum by enumeration of the 28 six-point subsets and separate convexity of hull area.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Start & Contacts & Area & Product at least 8\\
\midrule
0 & $0,1,3$ & 208 & Yes\\
1 & $1,3,5$ & 204 & No\\
2 & $2,3,5$ & 207 & Yes\\
3 & $3,5,7$ & 204 & No\\
\bottomrule
\end{tabular}
\end{center}
\noindent Indices start at zero. The table uses the incoming side at a polar vertex.
The exact solver \texttt{construct.py} tests both ends of every contact
edge, including simultaneous events. The data are in \texttt{unequal.json}.
The equality illustration on the first page uses \texttt{octagon.json}.
\phead{II.1}{Stability of the constrained maximum}
Write $[x,y]=x_1y_2-x_2y_1$ and $F(a,b,c)=[a,b]+[a,c]+[b,c]$. Let $B$ be an origin-symmetric convex body in the plane, $K=B^\circ$ and $A=|K|$. Put $L(B)$ equal to the maximum of $F(a,b,c)$ over contacts at three successive rays dividing $K$ into six equal-area sectors with their opposites, in counterclockwise order. A contact at $u\in\partial K$ is any $a\in B$ with $\langle a,u\rangle=1$.

Successive contacts follow the boundary of $B$ in weak positive order. Indeed the outward normals of supporting lines rotate monotonically around the boundary of a convex planar set. One elementary justification is to take the hull of the finitely many selected contacts and their negatives. The exposing directions for each of its faces or vertices appear in cyclic order, since the exterior angles of the polygon fill a turn. On a nontrivial exposed edge only its single normal can select an interior point. If this hull is a segment every determinant vanishes. Thus $F$ is the area of the symmetric hull, allowing repeated contacts, and is twice the area of the alternating triangle. The feasible set is compact. The equal-area condition is closed under limits of the rays, with a positive lower bound on their angular gaps, as shown in the corollary.

Let $\mathcal E$ denote the centered parallelograms and the convex octagons symmetric about the origin with equal ear areas. Define
\[
d_{\mathcal E}(B)=\inf\{d\ge0:P\subseteq B\subseteq(1+d)P,\ P\in\mathcal E\},\qquad \sigma(B)=A L(B)-8.
\]
\textbf{Theorem.} There are positive absolute constants $c,C$ such that
\[
c\,d_{\mathcal E}(B)\le \sigma(B)\le C\,d_{\mathcal E}(B).
\]
In particular $L$ has exactly the same equality family as the unrestricted six-vertex problem, even though it can be strictly smaller. Both $d_{\mathcal E}$ and $\sigma$ are invariant under invertible linear maps. The dual map preserves incidence and scales all polar sectors by the same factor. For negative determinant reverse the cyclic order.

\ttl{Reduction to a first variation}

The corollary and the area comparison give $8\le A L(B)\le A H_6(B)$. For an admissible comparison polygon with factor $1+d$ the last product is at most $8(1+d)^2$. Since $d_{\mathcal E}\le 1$ by a maximum-determinant inscribed diamond, this gives the upper estimate.

We first have
\[
d_{\mathcal E}(B)\le C_0\sqrt{\sigma(B)}. \tag{C.1}\label{secformula:1}
\]
For a polygon, every realized cut of Sections~\ref{sec:cert}--\ref{sec:sum} has $\operatorname{cut}\le 2L(B)$ by the equal-sector construction. In Section~\ref{sec:global} replace $D(B)$ by $L(B)$ in the upper bound on $\mathcal T$. All remaining inequalities through the projection to an equality polygon use only this upper bound and the geometry of the polar. Thus the same proof gives \eqref{secformula:1} for polygons. Under approximation by symmetric inscribed polygons $B_j$ as in the corollary, $\limsup L(B_j)\le L(B)$ by taking a convergent subsequence of maximizing contacts and polar points. Their incidence, sectors and determinants pass to the limit. Also $d_{\mathcal E}(B_j)\to d_{\mathcal E}(B)$ by the inclusions $B_j\subseteq B\subseteq(1+o(1))B_j$ and rescaling the comparison polygons. This proves \eqref{secformula:1}. In the zero case Section~\ref{sec:global}'s compact projection or the same compactness of normalized equality models gives $B\in\mathcal E$.

\phead{II.2}{A first variation near an equality body}
Suppose the claimed lower estimate fails. Take a sequence $B_n$ with $d_{\mathcal E}(B_n)>0$ and $\sigma(B_n)/d_{\mathcal E}(B_n)\to0$. By the upper bound $d_{\mathcal E}\le 1$ and \eqref{secformula:1} these distances tend to zero. After a linear change of coordinates for each $n$, choose
\[
P_n\subseteq B_n\subseteq(1+d_n)P_n,\qquad d_n=2d_{\mathcal E}(B_n),\qquad \sigma(B_n)=o(d_n).
\]
Section~\ref{sec:linear} gives the model $P_n=\operatorname{conv}\{y_{0,n},\ldots,y_{7,n}\}$ with
\[
y_0=(1,0),\quad y_1=(u,v),\quad y_2=(0,1),\quad y_3=(-v,u),\quad y_{i+4}=-y_i,
\]
where $u,v\ge0$, $u^2+v^2=1$. Suppress $n$ on model quantities when unambiguous. Write $s=u+v$, $D=1+s$ and $\ell=2/D$. Then $L(P_n)=D$, $|P_n^\circ|=4\ell$. Pass to a subsequence so the model parameters have limits. Stars below denote limits. All arguments allow $u_*v_*=0$.

Use affine counterclockwise parametrizations $U_i(t)$ of the eight successive polar segments, each dual to $y_i$, with $0\le t\le1$. In particular,
\[
U_0(t)=(1-t)(1,-u/(1+v))+t(1,v/(1+u)).
\]
Use quarter-turns and the reflection exchanging $y_0,y_1$, reversing $t$ for a reflection. Keep the limiting segments at repeated slots. Thus $\langle U_i(t),y_i\rangle=1$ and $[U_i,U_i']=\ell$ uniformly bounded away from zero. One slot has ordinary polar sector area $\ell/2$.

For $i=0,1,2,3$ form the profiles of the support function
\[
f_{i,n}(t)=\frac{h_{B_n}(U_{i,n}(t))-1}{d_n}.
\]
These convex functions have values in $[0,1]$. Pass to a further subsequence so that they converge locally uniformly on $(0,1)$ to convex functions $f_i$. This follows from the uniform secant bounds on each compact subinterval. Give the limits their continuous one-sided endpoint values. No convergence of the original endpoint values is assumed. Opposite slots have identical functions.

Radial integration as in Section~\ref{sec:linear} and bounded convergence give
\[
\begin{aligned}|B_n^\circ|&=4\ell_n-2\ell_n d_n\sum_i\int_0^1 f_i+o(d_n),\\
 L(B_n)&=D_n+\gamma d_n+o(d_n),\quad \gamma=\frac{D_*}{2}\sum_i\int_0^1 f_i.\end{aligned}\tag{C.2}\label{secformula:2}
\]
\ttl{Displacements of supporting points}
At a sequence $t_n\to t\in(0,1)$ where $f_i$ is differentiable, any maximizing point $x_n\in B_n$ for $U_{i,n}(t_n)$ satisfies
\[
\frac{x_n-y_{i,n}}{d_n}\longrightarrow p_i(t),\qquad
 \langle U_{i,*}(r),p_i(t)\rangle=f_i(t)+(r-t)f_i'(t) \quad(0\le r\le1). \tag{C.3}\label{secformula:3}
\]
In fact pairing the scaled displacement with $U_{i,n}(t_n)$ gives the profile value and pairing it with $U_{i,n}'$ gives a subgradient. The latter converges to $f_i'(t)$ by squeezing between two secant slopes, first passing to the limit at fixed interior endpoints and then shrinking the interval. The determinant bound makes the two pairings sufficient.

\phead{II.3}{Testing all phases}
Measure phase around the polar boundary in units of one eighth of its area, starting at the ray $U_{0,n}(0)$. In the model a point $U_{i,n}(t)$ has phase $i+t$. In the actual polar the phase of the same ray differs by $O(d_n)$ uniformly. Indeed $(1+d_n)^{-1}P_n^\circ\subseteq B_n^\circ\subseteq P_n^\circ$ controls every sector area and the total area by the same relative bounds. In particular, fixed phases in a slot interior give parameters $t_n\to t$ in \eqref{secformula:3}.

Take a starting phase $q\in(0,4/3)$ and the next two phases $q+4/3,q+8/3$. Away from a null set they occupy three different slots of the first four and \eqref{secformula:3} applies in each. At the model all four ordered triples have value $D_n$. For the contact in slot $i$ at parameter $t$, cyclically start at that contact and negate the wrapped points. This preserves $F$. The other two indices are $(i+1,i+2)$, $(i+1,i+3)$ or $(i+2,i+3)$ as $t$ lies in the first, second or last third.

For even slots set $(u',v')=(u_*,v_*)$, and for odd slots interchange the two. Below put $a=1+v'$, $b=1+u'$, $s_*=u'+v'$ and $e=v'/s_*$. For this slot the first-order contribution $G_i(t)$ is
\[
G_i(t)=w\big(f_i(t)+(r-t)f_i'(t)\big),\qquad
 (w,r)=
 \begin{cases}
 (a,0)&0<t<1/3,\\
 (s_*,e)&1/3<t<2/3,\\
 (b,1)&2/3<t<1 .
 \end{cases} \tag{C.4}\label{secformula:4}
\]
Indeed the three gradients in slot 0 are the clockwise rotations of $y_1+y_2$, $y_1+y_3$ and $y_2+y_3$. They equal $aU_0(0)$, $s_*U_0(e)$ and $bU_0(1)$ in the limit. Quarter-turns preserve the formula. Reflection reverses the slots and the parameter, interchanging the first and last weights and sending $e$ to $1-e$.

For almost every fixed $q$ the sum of the three contributions is at most $\gamma$ by the definition of the maximum and \eqref{secformula:2}. Integrate this limiting inequality over $0<q<4/3$. Each of the four slots is traversed once. The derivatives are integrable since the profiles are bounded convex functions with continuous one-sided extensions. Thus
\[
\sum_{i=0}^3 \left(3\int_0^1 G_i-2D_*\int_0^1 f_i\right)\le0. \tag{C.5}\label{secformula:5}
\]
\ttl{Which three contacts enter the average?}
In each row, the last column gives the parameters inside the listed
intervals. The three global phases traverse $[0,4]$ exactly once as $q$
ranges from 0 to $4/3$. Endpoints have measure zero.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Starting phase & Slots & Local parameters\\
\midrule
$(0,1/3)$   & $0,1,2$ & $q,\quad q+1/3,\quad q+2/3$\\
$(1/3,2/3)$ & $0,1,3$ & $q,\quad q+1/3,\quad q-1/3$\\
$(2/3,1)$   & $0,2,3$ & $q,\quad q-2/3,\quad q-1/3$\\
$(1,4/3)$   & $1,2,3$ & $q-1,\quad q-2/3,\quad q-1/3$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Equation \eqref{secformula:5} integrates the pointwise limiting inequality. It requires
no interchange of a limit with the integrals of the derivatives of $f_{i,n}$.
\phead{II.4}{Why every limiting profile is affine}
We show that each parenthesis is nonnegative and vanishes only on affine profiles. For this paragraph suppress $i$ and use $u',v'$ as above. Write $h=1/3$. Integration by parts on the three intervals, taking endpoint limits, gives
\[
\begin{aligned}\mathcal S(f)&=3\int_0^1 G-2D_*\int_0^1 f\\&=\int_0^1 w_0(t)f(t)\,dt-(1+3v'-u')f(h)-(1+3u'-v')f(2h),\end{aligned}
\]
where the density $w_0$ on successive thirds equals
\[
c_1=4+4v'-2u',\qquad c_2=4s_*-2,\qquad c_3=4+4u'-2v'.
\]
The functional annihilates affine functions, since $a+b+s_*=2D_*$ and $b+s_*e=D_*$. Let $K(z)=\mathcal S((z-t)_+)$ where $t$ is the function variable. For $0\le z\le h$ and $2h\le z\le1$ respectively,
\[
K(z)=c_1 z^2/2,\qquad K(z)=c_3(1-z)^2/2.
\]
The second expression uses the affine difference between the two orientations of the hinge. On the middle third $K$ is a quadratic with second derivative $c_2$. Its gap below the chord is at most $c_2/72$. As $c_1,c_3\ge 2$ and $c_2<4$, the chord has height at least $2/18$ and $K$ is strictly positive throughout the open interval $(0,1)$.

Every piecewise linear convex function is affine plus a sum of these hinges weighted by the nonnegative jumps of its slopes. Uniform linear interpolation therefore proves $\mathcal S(f)\ge0$. If $f$ is nonaffine, there are three fixed interior points with strictly increasing successive secant slopes. Include these points in the interpolants. The total slope jump on their closed span is bounded below by the secant difference. The kernel has a positive minimum there, proving strictness also in the limit.

Consequently \eqref{secformula:5} forces every $f_i$ to be affine. In \eqref{secformula:3} the displacement now equals a constant vector $p_i$ throughout the open slot, including for varying parameters converging to any interior point. The inequality integrated in \eqref{secformula:5} is an equality almost everywhere. Each of the four triples occurs on a phase interval of length $1/3$, with constant limiting contributions there. All four sums therefore equal $\gamma$.

\ttl{One representative for each direction interval}
Choose $x_{i,n}$ maximizing the functional with normal $U_{i,n}(1/2)$ on $B_n$ and extend by negation. Equivalently the actual polar contact direction is represented by
\[
U_{i,n}(1/2)\,/\,h_{B_n}(U_{i,n}(1/2)).
\] Equation \eqref{secformula:3} now implies $x_{i,n}=y_{i,n}+d_np_i+o(d_n)$. For all $0\le i<j<k\le3$,
\[
F(x_{i,n},x_{j,n},x_{k,n})=L(B_n)+o(d_n). \tag{C.6}\label{secformula:6}
\]
Here the contacts need not themselves come from one equal-sector triple. For each triple, choose a fixed phase in its open interval in Section~\ref{sect:II.3}. Its three contacts and the chosen representatives differ by $o(d_n)$ by \eqref{secformula:3}, giving \eqref{secformula:6}.

\phead{II.5}{Recovering every supporting edge}
Use $x_{0,n},x_{2,n}$ as basis. This transformation tends to the identity. The equations persist since all areas scale together, and equal polar sectors are preserved. In these coordinates suppress $n$ and write $x_1=(p,q)$ and $x_3=(-r,t)$. We have $p,q\ge0$ by cyclic order of the mid-slot contacts. The four values in \eqref{secformula:6} are
\[
1+p+q,\quad 1+r+t,\quad q+t+pt+qr,\quad p+r+pt+qr.
\]
Subtracting gives $r=q+o(d_n)$, $t=p+o(d_n)$ and $p^2+q^2=1+o(d_n)$. Normalize $(p,q)$ to unit length. This gives an equality model $Z_n$ with slots $z_i$ within $o(d_n)$ of $x_i$. In particular $L(Z_n)=L(B_n)+o(d_n)$ in these coordinates. The coordinate diamond in $Z_n$ gives $(1-o(d_n))Z_n\subseteq B_n$ by support comparison.

For the outer inclusion take the ray with linear functional
\[
x\longmapsto [x,z_{i+2}+z_{i+3}],\qquad 0\le i<8.
\]
At the model this is a positive multiple of the end normal $U_i(1)$ of its slot. The supporting value is $L(Z_n)-[z_{i+2},z_{i+3}]\ge1$. For model parameters $(u,v)$, the first two vectors representing the functionals are $(1+u,v)$ and $(u,1+v)$ with respective support levels $1+u$ and $1+v$. Quarter-turns give all the other cases. At $(1,0)$ or $(0,1)$ the tests include all four inequalities of the coordinate diamond. Pulled back to the previous coordinates, the ray has model phase $i+1+o(1)$ modulo 8. Indeed the basis change tends to the identity, the two models converge to the same parameters, and the ray of the end normal at each slot depends continuously on them. Convergence in angle implies convergence in phase because all polar radii stay bounded and total area is bounded below. The actual phase differs by $O(d_n)$ from the previous model phase.

Take a supporting point $x$ of $B_n$ in that direction. The next two actual equal-sector rays thus have phases tending to $i+2+1/3$ and $i+3+2/3$, modulo 8. Both are strictly inside their respective slots, uniformly even at coalescence. By \eqref{secformula:3} their contacts in the new coordinates are $z_{i+2}+o(d_n)$ and $z_{i+3}+o(d_n)$. Testing this admissible triple in $L(B_n)$ gives
\[
[x,z_{i+2}+z_{i+3}]\le L(Z_n)-[z_{i+2},z_{i+3}]+o(d_n).
\]
The supporting values are at least 1 and the eight unperturbed half-planes define $Z_n$. At a repeated slot the extra test is redundant and all genuine edges remain. Hence $B_n\subseteq(1+o(d_n))Z_n$. Together the two inclusions give $d_{\mathcal E}(B_n)=o(d_n)$, contradicting the choice $d_n=2d_{\mathcal E}(B_n)$. This proves the theorem.

Linear order is sharp. On the hexagons at the end of Section~\ref{sec:linear} the distance is positive and tends to zero. The two inequalities above exclude a higher power of the deficit in the distance estimate. No best comparison constant is asserted.

\end{document}